\documentclass[11pt,a4paper]{article}
\usepackage[margin=27mm,top=26mm,bottom=25mm,headheight=15pt,headsep=6mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage[sc]{mathpazo}
\usepackage{amsmath,amssymb,amsthm,fancyhdr,xcolor}
\usepackage[unicode=true,colorlinks=true,bookmarksopen=true]{hyperref}
\definecolor{coal}{HTML}{242424}
\definecolor{slate}{HTML}{494949}
\hypersetup{pdftitle={Scalar interference and the decision boundary at half a degree of freedom},
pdfauthor={Mack Grenfell},
pdfsubject={Information theory. Developed and written with OpenAI Codex under Mack Grenfell's direction. No human mathematical review or peer review.},
linkcolor=coal,citecolor=coal,urlcolor=coal}
\fancypagestyle{first}{\fancyhf{}\fancyfoot[C]{\small\thepage}}
\makeatletter
\renewcommand\section{\@startsection{section}{1}{\z@}{-3ex plus -1ex minus -.2ex}{1.3ex plus .2ex}{\normalfont\Large\bfseries\color{coal}}}
\makeatother
\newtheoremstyle{article}{8pt}{8pt}{\itshape}{}{\color{coal}\bfseries}{.}{.5em}{}
\theoremstyle{article}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\topic}[1]{\par\medskip\noindent{\color{coal}\bfseries #1.}\enspace}
\newcommand{\V}{\mathcal V}
\newcommand{\E}{\mathbb E}
\newcommand{\HH}{\mathcal H}
\newcommand{\rank}{\operatorname{rank}}
\newcommand{\eps}{\varepsilon}

\newcommand{\cv}{\mathcal D}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\begin{document}
\thispagestyle{first}
\begingroup\setlength{\parindent}{0pt}
{\fontsize{23}{27}\selectfont\bfseries Scalar interference and the decision\\
boundary at half a degree of freedom\par}
\vspace{9pt}
{\color{slate}Mack Grenfell\hfill 31 December 2026\par}
\vspace{14pt}
\small\textbf{Abstract.}
Each receiver hears its own signal and the sum of a specified set of
other signals. Can all users attain the same prescribed fraction of a
degree of freedom? At one half, a graph test answers the question.
For every fixed positive rational target below one half, even listing
all the graphs that pass is impossible. The obstruction persists on
acyclic graphs of bounded degree and bounded directed path length.
We prove a related undecidability theorem for the sum. The proof
recovers a group operation from independent signals by observing
differences through fresh additive noise.\par
\endgroup

\section{The two decisions}\label{intro}
The input is a finite loopless directed graph on $K\ge1$ users. With
$I_v=\{u:u\to v\}$, the channel at each use is
\[
              Y_v=X_v+\sum_{u\in I_v} X_u+Z_v .
\]
Each transmitter knows only its own independent message. There is no
feedback. Use scalar real or complex inputs, power $P$ per user, independent
standard Gaussian noises and vanishing average error. Write $\cv$ for
the closed high-power region in degrees of freedom. We also treat the
noiseless sum over any fixed finite field in symbols per use. Precise
limit conventions are given in Section~\ref{models}.

\begin{theorem}[Common target]\label{common}
Fix a rational $\rho\in[0,1]$. Ask whether some $d\in\cv$ has
$d_v\ge\rho$ for every $v$. For $0<\rho<1/2$ the yes set is not
computably enumerable, even on acyclic graphs with total degrees and
directed path lengths bounded by constants depending only on $\rho$.
For $\rho=0$ or $\rho\ge1/2$ there is a polynomial-time test.
\end{theorem}

\begin{theorem}[Sum under a promise]\label{total}
Fix a rational $0<\rho<1/2$. Given the promise
$\max_{d\in\cv}\sum_v d_v\le K\rho$, no algorithm halts on every equality
instance and diverges on every strict instance. This holds with bounded total degree
depending only on $\rho$. These graphs may contain directed cycles.
\end{theorem}

\noindent Both theorems allow arbitrary block codes. Over finite fields
they also hold for the closure of zero-error rates. The questions concern
exact membership and equality. We obtain no impossibility result for
approximation to a supplied positive tolerance.

\section{Codes, sums and the half-degree test}\label{models}
All messages are uniform, and all logarithms are binary. Use block length
$T$ and average squared norm at most $TP$ at each transmitter. Complex
noise is circular with unit second moment. Put
\[
 s(P)=\tfrac12\log P\quad\text{over }\mathbb R,\qquad
 s(P)=\log P\quad\text{over }\mathbb C .
\]
Take limits of $\log|\mathcal M_v|/(Ts(P))$ simultaneously over users
along sequences with $T,P\to\infty$ and error tending to zero, where
$\mathcal M_v$ is the message set. In the noiseless case use
$s=\log|\mathbb F|$ throughout and just $T\to\infty$. Take the closed
downward hull. Diagonal selection realizes closure points, and rates
can be reduced as explained below. The region is bounded by the
single-user bounds, so the maximum in Theorem~\ref{total} exists.
In the affirmative cases of our reductions, fixed finite-dimensional
schemes attain any fixed tolerance for all sufficiently large powers.

\topic{Relation to previous work}
The half-rate graph test is Jafar's internal-conflict criterion for
topological interference management \cite[Theorem 4.4]{Jafar}.
It also agrees, for unit gains, with the component test of
\cite[Theorem 5]{CI}. If one identifies the real region with the
Hausdorff limit of the normalized capacity regions using
\cite[Theorem 1]{CI}, that identification assumes the cited theorem.
We use the operational definition above and prove the required
unit-gain bounds directly.

Li \cite{Li} obtained undecidability results for network coding and
conditional information inequalities using, in particular, group
automorphisms. K\"uhne and Yashfe \cite{KY} encode group relations
by incidences in their work on matroid representability. We use their
group-existence theorem. Our converse must extract group relations
from arbitrary codes even when only limiting entropy equalities are
available. Sections~\ref{noise} and~\ref{arrows} address this step.

\begin{lemma}[Independent sums]\label{block}
Fix a positive integer $q$ and a feasible $d$. Set $r_v=qd_v$.
There are sequences of independent finite-valued variables $X_v$ in
a common abelian group, a scale $D\to\infty$, and limits
\[
 h(S)=\lim D^{-1}H\Big(\sum_{v\in S}X_v\Big).
\]
The function $h$ is increasing and submodular, $h(\varnothing)=0$,
$h(S)\le q$, and
\begin{equation}\label{increments}
 h(\{v\})=r_v,\qquad
 h(J\cup\{v\})-h(J)=r_v \quad(J\subseteq I_v).
\end{equation}
\end{lemma}

\begin{proof}
Use $D=Ts/q$ with $s=s(P)$ in the Gaussian case. A genie revealing
all other signals and Fano's inequality bound each normalized rate by
$1+o(1)$, by the Gaussian maximum entropy bound or the finite alphabet
size. For downward reduction choose independently uniform subsets
of the message sets at the required sizes, rounding down and capping
at the available sizes. Fix these choices and any independent random
seeds. Indeed the expected sum of errors still tends to zero and each
expected power stays within budget. Markov's inequality and a union
bound allow vanishing errors and at most a fixed power factor depending
on $K$. This factor can be absorbed by relabelling $P$. For zero error
one takes deterministic restrictions. Thus we can use deterministic
encoders with message entropies $Dr_v+o(D)$.

Over a finite field take $X_v$ to be the transmitted vector. In the
Gaussian models take componentwise floors of all real coordinates of the
transmitted vector, using both parts in the complex case. These are
finite-valued because the messages are finite. Any subset sum $S_X$
has second moment $O_K(T(P+1))$. Adding independent uniform unit-cube
noise gives differential entropy exactly $H(S_X)$ by disjoint cubes.
The Gaussian bound at the same mean squared norm gives
$H(S_X)\le Ts+O_K(T)$. In the field case the bound is $Ts$.

For either a total or an interference sum, let $Y=S_X+R+Z$ be its
unrounded noisy version. Each coordinate of $R$ is bounded by $K$.
Writing $h_{\rm diff}$ for differential entropy, we have
\[
 h_{\rm diff}(Y)=H(S_X)+h_{\rm diff}(Y\mid S_X)-H(S_X\mid Y)
                 =H(S_X)+O_K(T).
\]
Indeed $h_{\rm diff}(Y\mid S_X)$ lies between the noise entropy
(by conditioning also on $R$) and a constant times $T$ by the second
moment bound on $R+Z$. Also $H(S_X\mid Y)\le H(\lfloor R+Z\rfloor)
=O_K(T)$ by subtracting $\lfloor Y\rfloor$ and using the same cube
bound. No independence across time is needed.

By Fano, the entropy of the total sum minus that of the interference
sum is at least $Dr_v-o(D)$, since conditioning on the desired
message translates the interference observation. The rounding cost
is $o(D)$ in the Gaussian case and absent over a field. This difference
is at most $H(X_v)\le Dr_v+o(D)$. Pass to a common subsequence for
all finitely many sums. The increment upon adding a fresh summand
equals its mutual information with the new sum. It is nonnegative
and decreases under further independent addition by data processing.
This proves submodularity and extends the equality to every $J$ in
\eqref{increments}.
\end{proof}

\topic{Linear achievability}
Assign transmit subspaces $E_v$ in $n$ coordinates over the channel
field. If $E_v$ meets the sum of its incoming spaces only at zero,
a linear projection recovers $\dim E_v$ streams. This gives
$d_v=\dim E_v/n$ simultaneously when the condition holds everywhere.
Over a finite field recovery is exact. In the Gaussian models normalize
each fixed precoder to the power constraint. A fixed left inverse
after interference cancellation leaves a Gaussian channel with fixed
noise covariance and $\dim E_v$ independent input directions.
Coding over repetitions gives $\dim E_v\,s(P)+O(1)$ bits per block.
Take the power limit before increasing $n$. Fixed nonzero scalar gains
on the indicated links, including the direct links, preserve this
argument with the same transmit spaces.

\topic{At and above one half}
An edge $u\to v$ forces $d_u+d_v\le1$ by \eqref{increments}.
Above one half the graph must therefore be edgeless, which suffices.
At one half reduce to equal rates and use $q=2$. Group together
every pair of transmitters in a common $I_v$, taking transitive
closure. Each such pair has rank one since $h(I_v)\le1$.
Two rank-one elements of joint rank one can replace each other
in every set by submodularity. Hence no edge can be internal to
a class, since its endpoints have joint rank two. Conversely, if
there is no internal edge, assign distinct lines in a plane to the
classes. All interference at any receiver with interferers occupies
one line different from its desired line. Over a finite field take
a large enough finite extension and expand both coordinates over
the base field. This proves the polynomial test. The zero target
always succeeds.

\section{Measuring dimension with equal rates}\label{coordinate}
For the rest of the paper fix $0<\rho<1/2$ rational. Choose
\[
                \rho=p/q,\qquad p\ge 2,\qquad q\ge 2p+3 .
\]
Tripling the reduced numerator and denominator suffices. The spare
coordinates allow us to test a triple together with a reference
signal. We measure rates in units of $1/q$ as in Lemma~\ref{block}.
We call $h$ a rank, abbreviate unions by commas, and say that a list
$L$ spans $S$ if $h(L,S)=h(L)$. Spanning persists upon enlarging
$L$ and is transitive by submodularity.

Introduce one vertex $v_I$ for each $p$-subset of $[q]=\{1,\ldots,q\}$.
Write $\V(W)=\{v_I:I\subseteq W\}$ and $f(W)=h(\V(W))$. Use two
versions of the graph.
\begin{itemize}
\item In the acyclic version, order the vertices arbitrarily and
join each disjoint pair from earlier to later. For every $(q-p)$-set
$W$ add a new sink hearing all of $\V(W)$. Here every user has
prescribed rate $p$ in our units.
\item In the symmetric version, join disjoint pairs in both
directions and omit the sinks. Allow variable rates and arbitrary
additional incoming edges.
\end{itemize}
In isolation both versions have a linear realization in $q$ coordinates.
Use the coordinate space on $I$ at vertex $v_I$ and the complementary
coordinates of $W$ at its sink. The next result explains what remains
of this picture for arbitrary codes.

\begin{lemma}[Coordinate weights]\label{weights}
In the symmetric version the mean rate of the $p$-set vertices is at
most $p$. At equality, there are numbers $w_x\ge0$ of sum $q$ with
\begin{equation}\label{weightsum}
                   f(W)=w(W):=\sum_{x\in W}w_x
                         \qquad (|W|\ge p).
\end{equation}
In the acyclic version \eqref{weightsum} holds with all weights one.
In both conclusions, a nonempty family of $p$-sets connected by
single exchanges spans the full list on its union.
\end{lemma}

\begin{proof}
Put $r_I=h(v_I)$ and let $r$ be their mean. Two properties hold
in both settings. Pairwise disjoint sets give additive ranks, by
taking their vertices in an order with all forward edges and using
\eqref{increments}. Also
\begin{equation}\label{complement}
                 f(W)\le q-r_{[q]\setminus W}\qquad (|W|=q-p).
\end{equation}
In the symmetric case the complementary vertex hears the full list,
and in the acyclic case its rate equals that of the added sink.

\topic{Circular averages}
Let $\delta=q-2p$ and $m=\lfloor q/p\rfloor-1$, so $0<\delta<mp$.
In a cyclic ordering of $[q]$ let $X_i$ be the vertex on the
$p$ consecutive coordinates starting at $i$, with indices taken
modulo $q$. Let $a_j$ be the mean rank of $j$ successive vertices
over all cyclic orders and starts. For $j\le mp+1$ the underlying
coordinate interval has length $p+j-1\le q$. The increments of
$a_j$ decrease by submodularity, comparing insertion of the last
vertex with and without the first. We have
\[
         a_1=r,\qquad a_{\delta+1}\le q-r,\qquad
                       a_{mp+1}\ge(m+1)r .
\]
The upper bound follows from \eqref{complement}. The last interval
contains $m+1$ disjoint windows at spacing $p$. For example, when
$p=3$ and $q=10$, the first five starts cover seven coordinates,
and the seven starts contain the three disjoint windows in bold:
\[
\begin{array}{c@{\quad}ccccccc}
\text{start}&1&2&3&4&5&6&7\\
\text{window}&\mathbf{123}&234&345&\mathbf{456}&567&678&\mathbf{789}
\end{array}
\]
In general concavity gives
\[
 q-r\ \ge\ a_{\delta+1}\ \ge\
 r+\frac{\delta}{mp}(a_{mp+1}-r)\ \ge\ (1+\delta/p)r ,
\]
so $r\le p$.

Suppose $r=p$, as already holds in the acyclic case. Equality at
the interior point of the chord implies $a_j=p+j-1$ throughout
$1\le j\le mp+1$. Every increment after the first is bounded
above by that of the last vertex after its immediate predecessor,
and the two have the same average. Thus they agree at every start
in every order. Fix an order, write $r_i=h(X_i)$ and put
$d_i=h(X_{i-1},X_i)-r_{i-1}$. The $p+1$ windows ending at $i$
have rank at least $r_{i-p}+r_i$ by the two disjoint endpoints.
Again equality holds termwise by the average $2p$. Therefore
\[
                          r_i=\sum_{j=i-p+1}^i d_j .
\]
Give the coordinate entering $X_i$ on the right weight $d_i$.
Each window now has its weight sum, and so does the rank of
any list of up to $mp+1$ consecutive windows, counted on the union.
The bound at $\delta+1$ is tight termwise. Thus these weights sum to
$q$ by adjoining the complementary window, and $f(W)=w(W)$ on
intervals of size $q-p$. At this stage weights may depend on the order.

\topic{Shorter intervals}
Descend in the same order. Given an interval $W$ of size
$p\le\ell<q-p$, take its immediate neighbors $x,y$ on either side.
The two lists on $xW$ and $Wy$ intersect in $\V(W)$. Their union
contains all consecutive windows along $xWy$, since none covers
both endpoints. This path has rank $w(xWy)$, as
$\ell+2\le q-p+1\le (m+1)p$. Here juxtaposition denotes concatenation
of intervals. Submodularity yields
\[
           f(W)\le f(xW)+f(Wy)-w(xWy)=w(W).
\]
The consecutive windows in $W$ give the reverse bound. This proves
the formula on intervals of all lengths from $p$ through $q-p$.

\topic{Independence of the order}
For a fixed point $x$ and a $p$-set $S$ avoiding $x$, consider
$f(S\cup\{x\})-f(S)$. If $S'$ is one exchange away and also
avoids $x$, arrange $S\cup S'$ consecutively ending with $S$,
immediately followed by $x$. The difference equals
\[
             f(S\cup S'\cup\{x\})-f(S\cup S')
\]
since both are the weight of $x$ in this order. We used $p+2\le q-p$.
Reorder to end with $S'$ before $x$. The displayed quantity is
unchanged, so the original difference agrees for $S,S'$. Connectivity
by exchanges gives independence of $S$. In any order take the $p$
points just before $x$ to recover its weight this way. Thus the
weights are intrinsic. Every subset can be made consecutive, giving
\eqref{weightsum} through size $q-p$. In the acyclic case all
$p$-sums equal $p$, forcing equal weights by single exchanges.

\topic{Spanning and larger sets}
Two adjacent $p$-sets span the list on their union. Place them as
consecutive windows and use equality of their joint rank and the
rank of that list. Now grow a connected family one set at a time.
Suppose the list on the old union $U$ is spanned and the new set
is $R\cup\{x\}$ with $|R|=p-1$, $R\subset U$ and $x\notin U$.
For any $y\in U\setminus R$, the old list contains $R\cup\{y\}$.
The adjacent-pair assertion supplies every exchange in $R$ that
retains $x$ and introduces $y$. Iterating gives all $p$-sets in
$U\cup\{x\}$. A step introducing no new point costs nothing.

Consequently adjoining $x$ to any $U$ of size at least $p$ costs
at most $w_x$. Indeed it suffices to adjoin one such new vertex,
whose increment after an old adjacent vertex is $w_x$. Finally
$f([q])=q$ by taking the last $p$-set vertex in the acyclic order
(or any vertex in the symmetric graph) and the full list on its
complement. Starting at any $p$-set and ending at $[q]$ therefore
forces equality at every enlargement.
\end{proof}

\topic{Intersections}
If a list $S$ is spanned by both $\V(W_1)$ and $\V(W_2)$ and
$|W_1\cap W_2|\ge p$, it is spanned by $\V(W_1\cap W_2)$.
Indeed the union of the two lists spans the list on the union,
by exchange connectivity through a common vertex. Submodularity
applied after adjoining $S$ to both lists bounds the rank of their
intersection with $S$ adjoined by
$w(W_1)+w(W_2)-w(W_1\cup W_2)=w(W_1\cap W_2)$.

\begin{lemma}[Upper tests]\label{upper}
In the common-rate problem one can impose $h(S)\le t$ on a given
list of vertices for any integer $p\le t\le q-p$. The added graph
is acyclic with no edges into old vertices. In $qN$ dimensions,
if the spaces on $S$ together have dimension at most $tN+o(N)$,
the new vertices can simultaneously use $pN-o(N)$ streams.
\end{lemma}
\begin{proof}
Take a separate acyclic copy of Lemma~\ref{weights}. Fix a $t$-set
$T_0$ and for every $(q-p)$-set $W\supseteq T_0$ add a fresh sink
hearing $S$ and $\V(W)$. Since $\V(W)$ already has rank $q-p$,
it spans $S$. Intersecting all such $W$ leaves $T_0$, proving the
bound. Conversely choose a $tN$-space containing all but $o(N)$
dimensions of the span of $S$, and use it for the $t$ coordinate
blocks on $T_0$ in a basis of $q$ blocks of width $N$.
Use the coordinate realization for the copy. At each new sink the
interference has dimension at most $(q-p)N+o(N)$, leaving the
claimed number of transverse directions.
\end{proof}

Applying the lemma with $t=p$ to a pair of vertices will be called
binding them. A binding makes the two interchangeable in rank
calculations, since both singletons and their union have rank $p$.
The corresponding assertion about their probability laws will be
proved in Section~\ref{noise}.

\section{From a word to an interference graph}\label{graph}

\topic{The algebraic input}
Fix a finitely presented torsion-free sofic group $\Gamma$ with
undecidable word problem, as in K\"uhne and Yashfe
\cite[Theorem 2.11]{KY}, using the construction of Baumslag,
Gildenhuys and Strebel \cite{BGS}. Given a word $w$, form a finite
list of labels with designated identity $e$, query $z$ and equations
$gh=k$. Include generators and formal inverses with $ss^{-1}=e$.
Read each relator and the query by running products starting at $e$,
using fresh intermediate labels, ending at $e$ for each relator
and at $z$ for the query. An empty product is $e$. Include $eg=g$
and $ge=g$ for every label, including $e$. Hence a solution in any
group with $z\ne e$ implies $w\ne1$ in $\Gamma$, by the universal
property of a presentation. The converse follows by evaluation in
$\Gamma$. Computing the list requires no word comparisons in $\Gamma$.

Introduce three axes $A_1,A_2,A_3$ and a line $V_{ij}(g)$ for
each label $g$ and $1\le i<j\le3$. Call all of these symbols lines,
including the axes. For a list of lines write $R$ for the size of
their sum, in units in which each line has size one. We ask for
the following incidences:
\begin{equation}\label{table}
\begin{aligned}
 R(A_1,A_2,A_3)&=3,\\
 R(A_i,V_{ij}(g))=R(A_j,V_{ij}(g))&=2,\\
 R(A_i,A_j,V_{ij}(g))&\le2,\\
 R(V_{12}(h),V_{23}(g),V_{13}(k))&\le2 &&(gh=k),\\
 R(V_{12}(z),V_{12}(e))&=2 .
\end{aligned}
\end{equation}
The second and third rows are imposed for every $i<j$ and $g$.
Slots are distinct even when labels coincide. Equalities are
independence tests. We first interpret size as normalized dimension,
then as entropy of an independent sum with an added reference signal.

\begin{lemma}[Linear incidences]\label{linear}
If $w\ne1$, then over any field there are $N$-dimensional spaces
in $3N$ dimensions satisfying \eqref{table} with $R$ equal to
dimension divided by $N$, up to errors tending to zero. Over the
reals and complexes they can be chosen over the rationals.
\end{lemma}
\begin{proof}
We give the permutation argument in all characteristics, since
\cite[Lemma 2.13]{KY} is stated in characteristic zero. Soficity gives
permutations on $N$ letters for any prescribed finite part of the group,
with identity represented exactly, products respected up to normalized
Hamming error $\eps$ when all three entries are present, and each
nonidentity element fixing at most $\eps N$ points. One may take
disjoint copies to increase $N$. Use the group values of our labels
and the first $M$ positive powers of $w$. If $\pi$ represents $w$,
then $\pi^j$ differs from the representative of $w^j$ on at most
$(j-1)\eps N$ points by telescoping. Torsion-freeness gives $w^j\ne1$.
Every point on a cycle of length at most $M$ is fixed by one of
these powers, so there are at most $\sum_{j=1}^M j\eps N$ such points
and at most $N/M$ longer cycles. Let $M\to\infty$ with $M^2\eps\to0$.

The kernel of identity minus a permutation matrix consists of vectors
constant on each cycle, over every field. Discrepant columns bound
the rank of a matrix difference. The resulting matrices thus satisfy
\begin{equation}\label{matrices}
 L_e=I,\qquad \rank(L_gL_h-L_k)=o(N)\quad(gh=k),\qquad
                  \rank(I-L_z)=N-o(N).
\end{equation}
Use three coordinate blocks for the axes. Giving $V_{ij}(g)$ the
entries $u,-L_gu$ in blocks $i,j$ and zero elsewhere proves the
axis tests by invertibility. Cancel the middle block in the sum
of the first two product spaces to get $(u,0,-L_gL_hu)$.
Thus the product triple has dimension $2N+\rank(L_gL_h-L_k)$.
The last pair has dimension $N+\rank(I-L_z)$, proving the lemma.
\end{proof}

\topic{Implementing the list}
Add one reference symbol $B$. Each occurrence of a symbol uses a
fresh vertex with rate $p$. The following rules specify the graph.
\begin{enumerate}
\item For each line $X$, impose $h(B,X)=p+1$. For each independence
test of $k$ lines in \eqref{table}, impose
\begin{equation}\label{lower}
                 h(B,X_1,\ldots,X_k)=p+k.
\end{equation}
In both cases use a new acyclic coordinate graph from
Lemma~\ref{weights}. Place the $k+1$ occurrences on $p$-sets
sharing $p-1$ points with distinct last points. Their union has
size $p+k$, and the sets are exchange connected.
\item For each upper test of three lines, use fresh vertices and
Lemma~\ref{upper} to require
\begin{equation}\label{uppertest}
                 h(B,X_1,X_2,X_3)\le p+2 .
\end{equation}
Here $p+2\le q-p$ by our choice of scale.
\item List the occurrences of each symbol, including $B$, adding
an isolated copy if needed to have at least two. Bind successive
occurrences using separate upper tests at level $p$.
\end{enumerate}
Write $G(w)$ for this graph. All auxiliary vertices have the same
target as the occurrences. Before binding, every component has
bounded size depending only on $p,q$. Each occurrence enters at
most two bindings and its new outgoing edges end at sinks. No
auxiliary binding vertex participates in another binding. This
proves acyclicity and the asserted degree and path bounds. The
construction is effective and field independent.

\begin{proposition}\label{positive}
If $w\ne1$, the common target is feasible on $G(w)$ by linear
schemes in the limit.
\end{proposition}
\begin{proof}
In $qN$ dimensions enlarge each space from Lemma~\ref{linear}
by the same $(p-1)N$-space $C$ disjoint from the original three
blocks. Take $B=C\oplus F$, with $F$ a further independent
$N$-space. This fits since $p+3\le q$. Use these as the initial
spaces of all occurrences.

For each test \eqref{lower}, including the singleton tests, the
summands outside $C$ have joint dimension $(k+1)N-o(N)$. Keep
a maximal independent sublist of their concatenated bases and
replace the discarded $o(N)$ vectors by new independent vectors
in a fixed complement of $C$ containing the original blocks and
$F$. Work separately at each test. The resulting blocks, together
with a decomposition of $C$ into $p-1$ blocks, extend to a full
coordinate system. Use this system for that acyclic graph.

Every binding now involves two spaces whose sum has dimension
at most $pN+o(N)$, because each lost only $o(N)$ original basis
vectors. Each upper test \eqref{uppertest} involves spaces of total
span at most $(p+2)N+o(N)$ by Lemma~\ref{linear}. Lemma~\ref{upper}
completes all tests simultaneously since only new sinks hear the
old vertices in these extensions. Thus every user sends between
$pN-o(N)$ and $pN$ streams. All basis choices can be rational in
characteristic zero.
\end{proof}

For the converse, equality of two occurrences in rank calculations
alone does not supply a way to recover the products in
\eqref{table}. We next pass to laws of signals. Adding an independent
copy of $B$ will play the role of taking a quotient by the reference
space. This requires no common deterministic part of two signals.

\section{Entropy with a reference signal}\label{noise}
Use sequences of finite-valued random variables in abelian groups,
which may vary along the sequence. All list lengths are fixed.
Write $a\simeq b$ for $a-b=o(1)$ and $a\lesssim b$ for
$a\le b+o(1)$. We use normalized quantities, starting with
$H_0=H/D$ for the scale of Lemma~\ref{block}. Comparing laws
always means taking independent samples, even for two copies of
one law. A joint law of a tuple retains its internal dependence.

\topic{Small independent sums}
For independent $U,V,W$ in the same group consider the inequalities
\begin{align}
 F(U-W)+F(V)&\lesssim F(U-V)+F(V-W),\label{triangle}\\
 F(U+V+W)+F(W)&\le F(U+W)+F(V+W).\label{subadd}
\end{align}
For $F=H_0$ both hold without error. For the entropy triangle
inequality \cite{Tao}, the pair of differences determines $U-W$,
and conditioning its first entry further on $U,W$ leaves entropy
$H_0(V)$. The second inequality is data processing for the information
about $U$ in $U+W$ after adding $V$.

Here are the consequences we will use for either $H_0$ or a second
functional $F$ below. They require \eqref{triangle}--\eqref{subadd},
$F(-U)\simeq F(U)$ and $F(U+V)\ge F(U)$ for independent samples.
For laws of size $F(U)\simeq c$ write $U\sim_F V$ if
$F(U-V)\simeq c$, requiring also $F(V)\simeq c$. Then:
\begin{itemize}
\item A link implies self-equivalence of both endpoints, by applying
\eqref{triangle} through the other endpoint. On self-equivalent laws
this is an equivalence relation by the same inequality.
\item A self-equivalent law is equivalent to its negative. For
independent copies $U_1,U_2,U_3$,
\[
 F(U_1+U_2)\le F(U_1+U_2-U_3)
 \le F(U_1-U_3)+F(U_2-U_3)-F(-U_3)\simeq c .
\]
Thus a sum of size $c+o(1)$ between two size-$c$ laws also links
them, first comparing one to the negative of the other.
\item An independent sum of two members $U,V$ of one class stays
in it. With $W$ a fresh member, \eqref{subadd} bounds $F(U+V-W)$
by $c+o(1)$ and independent addition gives the lower bounds for
both $U+V$ and $U+V-W$. This also handles any fixed signed sum
of independent class members.
\item Replacing a summand by an equivalent law changes the size of
any independent sum by $o(1)$. In \eqref{triangle} use the negative
of the remaining sum for $W$ and apply the bound in both directions.
\end{itemize}

\topic{The noisy functional}
Take a law $B$ with $H_0(B)=O(1)$ and
$H_0(B-B')\simeq H_0(B)$ for an independent copy $B'$, with
$H_0(B)$ convergent. For a tuple $U$ of length $s$ let $N_s$ have
$s$ independent entries of law $B$, independent of the inputs and
any side data. Define
\begin{equation}\label{noisy}
 \HH(U)=H_0(U+N_s)-sH_0(B)=D^{-1}I(U;U+N_s).
\end{equation}
Write $\HH(U\mid J)$ for the average of this functional on the
ordinary conditional laws given $J$, with fresh noise.
Distinguish the increment $\HH(U:V)=\HH(U,V)-\HH(V)$.
With $t$ the length of $V$, the chain rule gives the exact identity
\begin{equation}\label{chain}
             \HH(U:V)=\HH(U\mid V+N_t).
\end{equation}
In particular a repeated entry is always measured with new noise.

\begin{lemma}[Noise calculus]\label{calculus}
The functional $\HH$ is nonnegative, increasing and submodular on
lists of labelled entries, and additive for independent tuples.
Ordinary conditioning decreases both its values and its increments
on average. Adjoining fixed integer linear combinations of entries
costs $o(1)$, uniformly in the input law. The independent-sum rules
above hold for $F=\HH$, also for tuples with componentwise addition.
\end{lemma}
\begin{proof}
Monotonicity follows from \eqref{chain} and nonnegativity from
\eqref{noisy}. Submodularity follows from that of the noisy readings
after subtraction of a modular function. Independence gives
additivity. Conditioning reduces the entropy of a noisy reading
on average and leaves the noise cost unchanged. For increments
use \eqref{chain} with the additional side data also conditioned
on. In particular for independent $U,V$, conditioning on $V$
gives $\HH(U+V)\ge\HH(U)$ by translation invariance.

For a new entry $L=\sum_i\sigma_i U_i$, $\sigma_i\in\{-1,0,1\}$,
subtract the corresponding combination of previous readings from
its noisy reading. The increment is between zero and
\[
             H_0\Big(B_0-\sum_i\sigma_i B_i\Big)-H_0(B)=o(1)
\]
for independent copies of $B$, by the independent-sum rules for
$H_0$. Repeated coefficients can first be handled by adjoining
copies. The bound is independent of the inputs, hence applies
after any selection of their law. Lists recoverable from one
another by integer linear operations have the same value up to
$o(1)$, by adjoining both lists. This includes sign changes.

For \eqref{triangle} the pair $(U-V,V-W)$ has, up to $o(1)$,
the same value as $(U-W,U-V)$. The increment of $U-V$ after $U-W$
is at least $\HH(-V)$ by \eqref{chain} and further conditioning on
$U,W$. Apply subadditivity on the original pair. For
\eqref{subadd} use ordinary data processing with $W+N_s$ in place
of $W$. This completes the proof.
\end{proof}

For coupled tuples $U,V$ with $\HH(U-V)\simeq0$, either can replace
the other in a joint list up to $o(1)$ in value. Indeed adjoin the
difference and recover the omitted tuple. This observation also
works on average after conditioning, by the uniform bound in
Lemma~\ref{calculus}.

\begin{proposition}[Consequences of a common rate]\label{laws}
If the target is feasible on $G(w)$, there are a reference law $B$
as above and self-equivalent line laws of $\HH$-size one up to
$o(1)$. The tests \eqref{table} hold up to $o(1)$ with
\[
               R(X_1,\ldots,X_k)=\HH(X_1+\cdots+X_k)
\]
on independent samples, with any choices of signs and representatives
of the same $\HH$-classes.
\end{proposition}
\begin{proof}
Use Lemma~\ref{block} at equal rates. Bindings give
$H_0(U+V)\simeq p$ for successive occurrences of size $p+o(1)$.
By the rules for $H_0$, each symbol belongs to one self-equivalent
class. Choose a representative per symbol, in particular for $B$.
The entropy of any independent sum in the tests is unchanged up
to $o(1)$ under these choices. By \eqref{noisy}, adjoining $B$ to
a sum of lines as an independent summand and subtracting $H_0(B)$
gives precisely the required $\HH$ of that sum. Thus
\eqref{lower} and \eqref{uppertest} give \eqref{table}, with
singletons of size one. For a line $X$ the ordinary law of $X-X'$
for independent copies is $H_0$-equivalent to $X$. Replacing it
in $H_0(X-X'+B)$ gives $\HH(X-X')\simeq\HH(X)$. The rules for
$\HH$ now justify all remaining replacements.
\end{proof}

\section{Recovering multiplication from the incidences}\label{arrows}
Write $\sim$ for $\sim_{\HH}$ at size one. All size statements in
this section allow $o(1)$ error. We give details of conditioning,
since a small increment in \eqref{chain} concerns a noisy reading
of the second tuple.

\begin{lemma}[Tuple recovery]\label{recover}
Suppose independent $P_1,\ldots,P_s$ in self-equivalent classes
of size one satisfy $\HH(\sum_i P_i)\simeq s$. For any coupling
$U=(U_i)$ with $U_i\sim P_i$, put $\Sigma U=\sum_i U_i$. Then
$\HH(U:\Sigma U)\simeq0$.
\end{lemma}
\begin{proof}
Take $P=(P_i)$ independent of $U$. Then
\[
 0\le\HH(U:\Sigma U)\le\HH(U+P:\Sigma(U+P))
 \lesssim\sum_i\HH(U_i+P_i)-\HH(\Sigma P)\simeq0 .
\]
The first comparison conditions the larger increment further on
$P$ using \eqref{chain}. The next uses the linear combination rule
and independent addition for the sum. The conclusion holds for
signed sums by changing signs. It applies to every subset of the
axes, since subadditivity for a sum follows by adjoining it to the
list and the triple has full size.
\end{proof}

\begin{lemma}[Selecting a conditional law]\label{selection}
Suppose $P$ is self-equivalent of size one and
$\HH(P\mid J)\simeq1$. A value $j$ of $J$ can be selected at each
index so that the conditional law of $P$ is equivalent to its
original law. One selection works for any fixed finite collection
of such requirements and any fixed finite list of nonnegative
errors of mean $o(1)$, making each error $o(1)$.
\end{lemma}
\begin{proof}
Take an independent original copy $P'$ independent also of $J$.
At a value $j$ write $u_j=\HH(P-P'\mid J=j)$ and
$v_j=\HH(P\mid J=j)$. Then $u_j\ge\max\{\HH(-P'),v_j\}$ by
independent addition. Both nonnegative differences have mean
$o(1)$ since $\E u_J\le\HH(P-P')\simeq1$ and $\E v_J\simeq1$.
Select a value of positive probability at which the sum of all
these errors and the extra ones is at most its mean.
\end{proof}

\topic{Lifting a line}
For $V=V_{ij}(g)$ we claim there is a self-equivalent pair $(a,b)$
with
\begin{equation}\label{lift}
 a\sim A_i,\qquad b\sim A_j,\qquad
        \HH(a,b)\simeq1,\qquad a-b\sim V .
\end{equation}
Start with independent $X=A_i,Y=A_j,Z=V$. Put $L=X-Y-Z$,
$J=L+N_1$. Since $\HH(L)\lesssim2$, \eqref{chain} gives
\[
 \HH(X,Y,Z\mid J)=\HH(X,Y,Z:L)\gtrsim1,\qquad
 \HH(L\mid J)\simeq0 .
\]
Here and below $a\gtrsim b$ means $b\lesssim a$. The second estimate
uses a second reading of $L$ and the linear combination rule.
For any one entry, say $X$, put $Q=Y+Z$. By the pair tests,
$\HH(Y,Z:Q)\simeq0$ by Lemma~\ref{recover}. Hence
\[
 \HH(X,Y,Z\mid J)
 \ \lesssim\ \HH(X,Q\mid J)
 \ \lesssim\ \HH(X\mid J)+\HH(L\mid J).
\]
Indeed the omitted increment after $(X,Q)$ can only decrease on
average under conditioning, and $Q=X-L$. Taking the signed sum of
the other two entries gives the identical bounds for $Y$ and $Z$.
Each marginal therefore retains size one on average. Use
Lemma~\ref{selection} on all three, including as errors the conditional
size of $L$ and the omitted increment of $(Y,Z)$ after $(X,Q)$.
The selected joint law has size one. Take $(a,b)$ to be its first
two entries. Under this law $a-b$ differs from the selected $Z$
by a variable of size zero, so comparison with an independent
original $V$ gives \eqref{lift}.

For two independent pairs satisfying \eqref{lift} for the same line,
the marginal differences are in the respective axis classes. Their
signed sum $(a-b)-(a'-b')$ has size one. By Lemma~\ref{recover} the
pair of differences also has size one. This proves self-equivalence
and uniqueness up to equivalence. Conversely, if two pairs are
equivalent and their respective differences have size one, the
differences are equivalent. Apply the difference map to the pair
of differences and use the lower bound from independent addition.

\topic{Arrows}
Use the axis classes as three objects. An arrow from $i$ to $j$
is an equivalence class of self-equivalent pairs $(a,b)$ of size
one with $a\sim A_i$ and $b\sim A_j$. Each coordinate has zero
increment after the other. To compose with $(c,d)$ from $j$ to
$\ell$, take a coupling of representatives satisfying
\begin{equation}\label{match}
                         \HH(c-b)\simeq0
\end{equation}
and take the class of $(a,d)$. We verify that this defines a
groupoid, an associative system of arrows with identities and
inverses.

\begin{lemma}\label{composition}
The required couplings exist, the resulting class is independent
of all choices, and composition is associative.
\end{lemma}
\begin{proof}
First suppose a coupling is given. Its full size is one. Starting at
$a$, adjoining $b$ has zero increment, then adjoining $c$ costs at
most $\HH(c-b)+o(1)$, then adjoining $d$ costs zero. The endpoint
pair therefore has size one.

Compare any two such couplings independently, writing $\Delta a$
and so on for the differences. By equivalence of the input pairs,
$(\Delta a,\Delta b)$ and $(\Delta c,\Delta d)$ each have size one,
as do all their marginals by the class rules. Moreover
$\HH(\Delta c-\Delta b)\simeq0$ by \eqref{match} for both couplings
and the linear combination rule. The preceding traversal gives
size one for all four differences together, so the endpoints are
equivalent. Comparing with an independent copy proves self-equivalence
of the output.

For existence take $l=2$ or $3$ independent pairs
$(a_i,b_i)$ with matching successive classes. Write $P$ for their
whole list and let
\[
        L=(a_{i+1}-b_i)_{1\le i<l},\qquad J=L+N_{l-1}.
\]
Each difference has size one by independence and equivalence, so
$\HH(L)\lesssim l-1$ and
$\HH(P\mid J)=\HH(P:L)\gtrsim1$. The conditional size of $L$
is zero on average by a second reading. Both increments within
each pair remain zero on average by Lemma~\ref{calculus}.
Starting with any one coordinate, traverse the chain in both
directions. Across a pair pay the appropriate increment, across
a junction pay at most the size of its difference up to $o(1)$.
Submodularity shows that the average conditional size of $P$
is at most that of the starting coordinate plus $o(1)$.
Every coordinate, and hence every pair, thus retains size one
on average, since conditioning cannot increase their sizes on
average. Select a common $J=j$ by Lemma~\ref{selection} for the
pairs and coordinates, including the conditional size of $L$ as
an error. This realizes all the matches. With three pairs the
same joint law realizes both parenthesizations, since the first
two or last two may be replaced by their actual endpoint pair.
\end{proof}

A diagonal pair $(a,a)$ gives an identity independent of the chosen
representative by the linear combination rule. Reversing a pair
gives its inverse. Indeed in these products one can use the same
sample on both sides of a match. This proves the groupoid assertions.

\begin{proposition}\label{read}
The laws in Proposition~\ref{laws} imply $w\ne1$ in $\Gamma$.
\end{proposition}
\begin{proof}
Let $P_{ij}(g)$ denote the arrow of \eqref{lift}. Fix $gh=k$ and
take independent representatives $(a_h,b_h),(a_g,b_g),(a_k,b_k)$
of the lifts on $12,23,13$ respectively. Put
\[
              U=a_h-a_k,\qquad L=a_g-b_h,\qquad W=b_k-b_g .
\]
Their sum is the sum of the first two line differences minus the
third. Thus $\HH(U+L+W)\lesssim2$ by the product test.
Each of $U,L,W$ belongs to its respective axis class. Although
they are dependent, Lemma~\ref{recover} gives
$\HH(U,L,W)\lesssim2$. With $J=L+N_1$, we obtain
\[
                    \HH(U,W\mid J)=\HH(U,W:L)\lesssim1 .
\]
For every $j$ of positive probability the third pair is independent
of the first two under conditioning on $J=j$ and keeps its original
law. Hence
\[
       \HH(U,W\mid J=j)-\HH(-a_k,b_k)\ \ge\ 0
\]
by independent addition. This excess has mean $o(1)$, so include
it in the selection for the two-pair composition of
Lemma~\ref{composition}. At the selected value, $(U,-W)$ is the
difference of the resulting endpoint pair $(a_h,b_g)$ and the
independent third pair. Its size is one by sign invariance. Thus
\begin{equation}\label{product}
                     P_{23}(g)P_{12}(h)=P_{13}(k).
\end{equation}

Let $C_1$ be the identity at object 1, $C_2=P_{12}(e)$ and
$C_3=P_{13}(e)=P_{23}(e)C_2$. Set
$L_{ij}(g)=C_j^{-1}P_{ij}(g)C_i$ in the automorphism group at 1.
All three $L_{ij}(e)$ are the identity. Applying \eqref{product}
to $eg=g$ and $ge=g$ gives
$L_{12}(g)=L_{13}(g)=L_{23}(g)$, say $L(g)$. Then
$L(g)L(h)=L(k)$ for all recorded equations. If $L(z)=L(e)$, the
two lifts on $12$ are equivalent, hence their line differences
are equivalent by the observation after \eqref{lift}. Their
independent sum would have size one, contradicting the final
test of \eqref{table}. This gives a group solution with the query
nonidentity and proves the assertion.
\end{proof}

\topic{Conclusion for the common target}
Propositions~\ref{positive}, \ref{laws} and~\ref{read} give
\[
         (\rho,\ldots,\rho)\in\cv(G(w))
                       \quad\Longleftrightarrow\quad w\ne1 .
\]
Identity words are computably enumerable by listing products of
conjugates of relators and their inverses and using free reduction.
If nonidentity words were also enumerable, running both procedures
would decide the word problem. Thus no recognizer for the affirmative
graphs exists, even with the stated graph restrictions. Together
with Section~\ref{models} this proves Theorem~\ref{common}.

\section{Forcing equal rates at the sum bound}\label{sum}
We now use the symmetric graph of Lemma~\ref{weights}. Its
vertices can have unequal rates at equality. To remove that
freedom we compare coordinate systems.

\topic{An outside vertex}
Suppose the mean of a symmetric copy equals $p$ and a vertex $u$
outside it sends to every $v_J$ with $J\cap I=\varnothing$,
for a fixed $p$-set $I$. For any $(q-p)$-set $W\supseteq I$ the
receiver at the complement hears $\V(W)$ and $u$. By
\eqref{increments} and \eqref{weightsum},
\[
         h(\V(W),u)\le q-w([q]\setminus W)=w(W)=h(\V(W)).
\]
The intersection argument in Section~\ref{coordinate} shows that
$v_I$ spans $u$. In particular $r_u\le r_I$.

\begin{lemma}[Equality in the mean]\label{equalize}
There is a finite graph depending only on $p,q$ whose mean rate is
at most $p$ in our units, even with extra incoming interference.
Equality forces rate $p$ at every vertex. In isolation it has a
linear realization of rate $p$ at each vertex with a distinguished
vertex on any prescribed $pN$-space and its interference inside
any prescribed complement in $qN$ dimensions.
\end{lemma}
\begin{proof}
Use a disjoint symmetric copy for each of the following bases of
a $q$-space. Start with the standard basis. For each $i<j$ include
two further bases, one replacing $e_i$ by $e_i+e_j$, the other
replacing $e_j$ by $e_i+e_j$. A vertex represents the span of its
$p$ basis vectors. Link the following pairs of vertices in
different copies:
\begin{itemize}
\item Between the original basis and each changed basis, pair the
vertices on any $p$ unchanged vectors.
\item Between the two bases for $i,j$, pair the vertices on the
sum vector and any $p-1$ of the $q-2$ other original vectors.
\end{itemize}
For each pair send each vertex to all the other's original
disjoint-set neighbors in the other's copy. These edges simply
duplicate an interference space in the displayed linear
realization, over every field. Replace every line by its tensor
product with an $N$-space. Use the first $p$ coordinates of the
original basis for the distinguished vertex. A simultaneous change
of basis in $qN$ dimensions places this space and its coordinate
complement as prescribed.

The bound follows by summing Lemma~\ref{weights} over the copies.
At equality every copy has equality, and the outside-vertex
argument in both directions gives equal rates on each linked pair.
For one replacement, all $p$-sums of weights on the $q-1$ unchanged
vectors agree between the two bases. The weight differences are
equal by exchanging one vector at a time, since $q-1\ge p+1$.
Their common value is zero by any one $p$-sum. By the total $q$,
the new vector inherits the weight of the displaced vector.
Comparing the second type of pair now gives $w_i=w_j$ for each
$i<j$ in the original basis. All weights in all copies are
therefore one, proving the assertion.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{total}]
For each vertex $v$ of $G(w)$ attach a separate copy of
Lemma~\ref{equalize}, identifying its distinguished vertex with
$v$. The copies partition the resulting $K$ vertices, with the old
edges left in place. Degrees remain bounded in terms of $\rho$.
The mean bound in each copy proves the promise. At equality all
rates must equal $p$ in our units. On restricting to the original
vertices, the same independent variables still satisfy
\eqref{increments} because the old interference sets are subsets
of the new ones. The converse in Sections~\ref{graph}--\ref{arrows}
therefore forces $w\ne1$.

Conversely suppose $w\ne1$. Use the spaces of
Proposition~\ref{positive}. At an old vertex $v$ let $E$ be the
desired space of dimension $pN-b$, where $0\le b=o(N)$, and
let $J$ be the old interference space, disjoint from $E$.
Choose a subspace of $J$ of dimension
$\min\{\dim J,(q-p)N\}$, then extend it and $E$ to complementary
spaces $C,F$ of dimensions $(q-p)N,pN$ respectively, with
$E\subseteq F$. Use the realization of Lemma~\ref{equalize} for
$F,C$, restricting the distinguished transmitter to $E$.
All new interference at $v$ lies in $C$. Since
$\dim J\le(q-p)N+b$, the image of $J$ modulo $C$ has dimension
at most $b$. Hence $E\cap(J+C)$ has dimension at most $b$.
Trim this intersection by keeping a complement inside $E$.
At least $pN-2b$ streams remain. Make the choices using the original
spaces at all vertices before trimming. Reducing any transmit space
only shrinks interference elsewhere. Thus all users approach the
target and equality holds in the closed region. The same
nonenumerability argument as for Theorem~\ref{common} applies on
these promised inputs.
\end{proof}

\topic{An acyclic variant at one third}
When $\rho=1/3$, one may instead attach seven positions to each
old vertex, counting the old vertex as position 1. Join positions
at circular distance one or two, directing each edge from smaller
to larger. Every three consecutive circular positions have total
rate at most one in ordinary units, by ordering their vertices
numerically and telescoping \eqref{increments}. Adding the seven
bounds gives at most $7/3$. Equality makes consecutive triple
sums equal, so the rates have period three modulo seven and hence
are all $1/3$.

For the extension put $n=qN/3$ and include the old space in the
first summand of a decomposition into three $n$-spaces. In these
coordinates give positions 1 through 7 the following lines tensored
with an $n$-space, restricting position 1 to the old space:
\[
                e_1,\ e_2,\ e_3,\ e_1+e_2+e_3,\ e_1,\ e_2,\ e_3 .
\]
Position 1 gets no new interference. Positions 2, 3 and 4 have
interference in the spans of $e_1$, of $e_1,e_2$, and of $e_2,e_3$
respectively. Writing $s=e_1+e_2+e_3$, the last three positions
have interference in the spans of $(e_3,s)$, $(s,e_1)$ and
$(e_1,e_2)$ respectively. Each desired line is transverse over
any field. This proves the sum result at one third with acyclicity
and bounded directed path length as well.

\section{Scope and verification}\label{scope}
\topic{How close can a negative instance be?}
Let the deficit be $\rho-\max_{d\in\cv}\min_v d_v$ in the common
problem or $K\rho-\max_{d\in\cv}\sum_v d_v$ in the promised problem.
On the respective reduced families there is no computable strictly
positive function of $K$ bounding every positive deficit from below.
Otherwise compute a smaller positive rational and enumerate
subspace schemes of all dimensions until the achieved objective
exceeds the target minus this rational. Use rational matrices in
the Gaussian models and base-field matrices in the finite model.
The required disjointness tests are finite rank computations.
Every affirmative instance in the reduction eventually passes by
the constructions, and no negative instance can pass. This would
recognize the nonidentity words. The argument does not convert a
numerical approximation into a decision at equality.

\topic{Gains}
The linear constructions use the same directions for every fixed
nonzero assignment on the present links. In particular the negative
algorithmic results persist if success is required for all such
assignments, since the all-ones assignment is included. Power
thresholds may depend on the gains. The converse excluding arbitrary
codes on negative instances is for the unit-gain assignment.

\topic{Checks and provenance}
The accompanying script checks the half-rate test on four users and finite examples of the coordinate
and basis constructions, the incidence ranks and the seven-position
extension. These computations do not verify the limiting entropy
argument. This paper was developed and written with OpenAI Codex
under Mack Grenfell's direction. It has received no human
mathematical review or peer review.

\end{document}